\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,accsupp}
\usepackage[colorlinks,linkcolor=blue!50!black,citecolor=blue!50!black,
            urlcolor=blue!50!black,hypertexnames=false,
            pdftitle={Short arithmetic progressions in one Pascal column}]{hyperref}
\input{glyphtounicode}
\IfFileExists{glyphtounicode-cmr.tex}{\input{glyphtounicode-cmr.tex}}{}
\let\originalmapsto\mapsto
\renewcommand{\mapsto}{\mathrel{\BeginAccSupp{method=hex,unicode,ActualText=21A6}%
  \originalmapsto\EndAccSupp{}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\renewenvironment{abstract}{%
  \begin{quote}\small\noindent\textbf{Abstract.}\enspace\ignorespaces
}{\end{quote}}
\begin{document}

\begin{center}
  {\Large\bfseries Short arithmetic progressions in one Pascal column}
\end{center}

\begin{abstract}
For $2\le k\le a<c<b$, we study arithmetic progressions in column $k$
of Pascal's triangle at rows $a,c,b$. For $b-a\le 3$, the solutions
have gaps $(2,1)$ and $(k,c)$ runs through a single orbit starting at
$(7,16)$. For spans four and five we give necessary and sufficient
polynomial criteria. We leave the solutions at these spans unclassified
as $k$ varies. For fixed $k\ge 2$
and fixed positive gaps $c-a$ and $b-c$, there is at most one starting
row $a\ge k$, and bisection decides whether it exists.
\end{abstract}

\raggedbottom

\section{Overview and main results}\label{sec:1}

Set $B_j(n)=\binom nj$, defined by $B_0(n)=1$, $B_{j+1}(0)=0$, and $B_{j+1}(n+1)=B_j(n)+B_{j+1}(n)$.
For nonnegative integers $k,a,c,b$, write
\begin{equation}\tag{AP}\label{eq:ap}
  B_k(a)+B_k(b)=2B_k(c)
\end{equation}
for the progression equation. We study it on $2\le k\le a<c<b$.
The row gaps are $d=c-a$ and $e=b-c$, and the span is $b-a=d+e$.

The positive entries in columns two and three are the triangular and
tetrahedral numbers, respectively. For a related question,
Ulas~\cite[Theorem~4.1, p.~7]{ulas} constructs infinitely many three-term
arithmetic progressions of reciprocals of triangular numbers. Here the
terms are the column entries themselves, and we constrain the distances
between their rows.

\begin{theorem}[Short spans and fixed gaps]\label{ap}
\leavevmode
\begin{enumerate}
  \item \emph{Span at most three (\S\S\ref{sec:2}--\ref{sec:3}).} The conditions
  $2\le k\le a<c<b$, $b-a\le 3$ and \eqref{eq:ap} hold together
  if and only if $a+2=c$, $b=c+1$ and $(k,c)$ lies in the
  forward orbit of
  \[
  (k,c)\mapsto(3c-k,\,8c-3k-2)
  \]
  starting at $(7,16)$. For example, the seed $(7,16)$ gives $(a,c,b)=(14,16,17)$ and
  \[
  \binom{14}{7}+\binom{17}{7}=3432+19448=22880=2\cdot 11440=2\binom{16}{7}.
  \]
  Every iterate supplies admissible indices, and the first coordinate strictly increases,
  so infinitely many columns are represented.
  \item \emph{Span at most five (\S\ref{sec:4}).}
  Suppose $2\le k\le a<c<b$ and $b-a\le 5$. Then \eqref{eq:ap} holds
  if and only if the gaps and the corresponding condition occur together
  in one row of the following table.
  \[
  \begin{array}{cl}
    (d,e) & \text{Condition}\\ \hline
    (2,1) & (k,c)\text{ belongs to the orbit in part 1}\\
    (3,1) & P_{3,1}(k,c)=0\\
    (4,1) & P_{4,1}(k,c)=0\\
    (3,2) & P_{3,2}(k,c)=0
  \end{array}
  \]
  The cubic and two quartics are given in \S\ref{sec:4}. We leave
  the solutions of spans four and five unclassified as $k$ varies.
  \item \emph{Arbitrary fixed gaps (\S\ref{sec:5}).}
  Fix integers $k\ge 2$ and $d,e>0$. Set $c=a+d$ and $b=a+d+e$.
  There is at most one $a\ge k$ satisfying \eqref{eq:ap}. Any such row satisfies
  \[
    k\le a<(1+d(d+e))(k-1).
  \]
  Bisection decides existence and returns the row if it exists.
  In the notation of the Lean statement, for every nonnegative integer $a$,
  \[
    \texttt{solve}\ k\ d\ e=\texttt{some}\ a
    \quad\Longleftrightarrow\quad
    k\le a \ \text{and}\ B_k(a)+B_k(a+d+e)=2B_k(a+d).
  \]
\end{enumerate}
\end{theorem}

\section{Shape and cancellation}\label{sec:2}

\begin{lemma}[Gap reduction]
Every progression has $d>e$. For $(d,e)=(2,1)$ the progression
condition is equivalent to $c^2-3kc+2c+k^2-1=0$.
\end{lemma}
\begin{proof}
The recurrence proves positivity for $j\le n$ by induction. In our domain the
first difference of $B_k$ is $B_{k-1}$, strictly increasing because its difference
is positive. If $d\le e$, the first $d$ differences on
the right already sum to more than all those on the left. Hence $d > e$, so
the only possibility at span at most three is $(d,e)=(2,1)$.

Induction on the row in Pascal's recurrence gives $(j+1)B_{j+1}(n+1)=(n+1)B_j(n)$.
Subtracting the recurrence contribution gives $(n+1-j)B_j(n+1)=(n+1)B_j(n)$.
For the gap pair $(d,e)$ put
\[
A=\prod_{i=0}^{d-1}(c-i),\quad E=\prod_{i=0}^{d-1}(c-i-k),\quad
D=\prod_{i=1}^{e}(c+i-k),\quad G=\prod_{i=1}^{e}(c+i).
\]
Then $A B_k(a)=E B_k(c)$ and $D B_k(b)=G B_k(c)$. The progression condition is
equivalent to $ED+AG-2AD=0$ because $AD,B_k(c) > 0$. For $(2,1)$ the expression
is $-kQ(k,c)$ with
\[
Q(k,c)=c^2-3kc+2c+k^2-1.
\]
Here $k > 0$, so cancelling it loses no solutions.
\end{proof}

\section{Descent by exchanging roots}\label{sec:3}

\begin{proof}[Proof of Theorem~\ref{ap} for spans at most three]
Because $Q(k,c)=0$ is monic quadratic in both $c$ and $k$ separately, Vieta's
relations supply two involutions on its integer points: swapping $c$ for the
other $c$-root $v=3k-c-2$, and then swapping $k$ for the other $k$-root
$u=3v-k$. Since $c>k$ on our domain, each half-step moves to the smaller root
of its quadratic, producing a strict descent in the first coordinate.

Concretely, assume $Q(k,c)=0$, $k\ge2$, and $c\ge k+2$. With $v=3k-c-2$ and
$u=3v-k$, direct substitution gives
\[
cv=k^2-1,\qquad Q(u,v)=0,\qquad
(k-v)(u-v)=-(v-1)^2,\qquad (k-1)(u-1)=v(v-1).
\]
Thus $0 < v < k$ since $c > k$. If $v=1$, the sum and product equations give
$(k-2)(k-1)=0$, forcing $k=2$, $c=3$, outside the range. Hence $v\ge2$, and the
last two identities force $2\le u < v$.

The inverse of $(k,c)\mapsto(u,v)$ is precisely the forward map
$(u,v)\mapsto(3v-u,\,8v-3u-2)$ from \S\ref{sec:1}. When $v=u+1$ the equation
becomes $(u-2)(u+1)=0$, giving $(2,3)$ and thus the seed $(7,16)$. Otherwise
$v\ge u+2$ and strong induction applies because $u < k$. Conversely, the seed
satisfies $Q(7,16)=0$, and the forward transformation preserves $Q$ and both
inequalities by substitution; in particular each natural-number subtraction in
the orbit agrees with integer subtraction. This proves both implications.
\end{proof}

\clearpage
\section{Polynomial criteria for spans four and five}\label{sec:4}

\begin{proof}[Proof of the criteria in Theorem~\ref{ap}]
Strict convexity leaves three additional gap pairs $(3,1)$, $(4,1)$, and $(3,2)$.
For the three remaining gap pairs, the resulting equations are cubic or quartic.
By the denominator-clearing reduction of \S\ref{sec:2}, the exact necessary
and sufficient condition in each case is the vanishing of
$-(ED+AG-2AD)/k$. For $(3,1)$ the polynomial is the cubic
\[
P_{3,1}(k,c)=2c^3-6kc^2+(4k^2+6k-6)c-k^3-2k^2+k+2.
\]
For $(4,1)$ and $(3,2)$ the conditions are the vanishing of the quartics
\begin{align*}
P_{4,1}(k,c) &= 3c^4 - (10k+8)c^3 + (10k^2+30k-7)c^2 \\
             &\quad - (5k^3+20k^2+15k-22)c + k^4+5k^3+5k^2-5k-6, \\
P_{3,2}(k,c) &= c^4 - (8k-6)c^3 + (10k^2-6k-5)c^2 \\
             &\quad - (5k^3-19k+12)c + k^4-5k^2+4,
\end{align*}
respectively. Each expanded identity holds over $\mathbb{Z}$. At $k=2$ the
second quartic gives $(a,c,b)=(4,7,9)$. These equations characterize all
solutions of spans four and five, but no exhaustive list across varying columns
is claimed.
\end{proof}

\section{A decision procedure for every pair of gaps}\label{sec:5}

Whereas \S\S\ref{sec:2}--\ref{sec:4} vary the column $k$ at bounded span, one
can instead fix any column $k\ge 2$ and any positive gaps $(d,e)=(c-a,b-c)$ and
decide existence of a solution in finitely many steps. Write $j=k-1$, $B=B_k$,
and $F=B_j$, so $B(n+1)-B(n)=F(n)$.

\begin{lemma}[Strict translation]
If $B(a)+B(b)\le2B(c)$, every positive translate satisfies the
strict inequality.
\end{lemma}
\begin{proof}
For this fixed $c$ define
\[
S(i)=(c-j)B(i+1)-cB(i).
\]
The adjacent identity gives
\[
S(i+1)-S(i)=(c-i-1)(F(i+1)-F(i)).
\]
Thus $S(a)\le S(c)$ and $S(b) < S(c)$, with strictness already at the first
step to the right. Adding and using the hypothesis yields $B(a+1)+B(b+1) < 2B(c+1)$
since $c-j > 0$. Induction gives the strict inequality for every positive translate.
In particular, two different starting rows cannot both satisfy equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ap} for fixed gaps]
We can reject $d\le e$ by the gap reduction. Assume $d>e$ and
suppose equality holds. Put $M=a+1-j > 0$. For $a\le i < b$ the adjacent identity gives
\[
M(F(i+1)-F(i))\le(i+1-j)(F(i+1)-F(i))=jF(i)\le jF(b).
\]
Summing yields $M F(i)\ge (M-(b-a)j)F(b)$ for $a\le i\le b$. The left interval
has sum at least $d(M-(b-a)j)F(b)$ after multiplication by $M$, whereas the
right interval has sum at most $e M F(b)$. Equality of the original sums and
$F(b) > 0$ imply
\[
M\le(d-e)M\le d(b-a)j,\qquad
a < (1+d(d+e))(k-1).
\]

Put $U=(1+d(d+e))(k-1)$. Start with the closed integer interval
$[k,U]$, where $U$ itself cannot be a solution. While more than one
candidate remains, probe the lower midpoint $m$. If
$B(m)+B(m+d+e)\le2B(m+d)$, discard all larger indices by strict
translation. Otherwise discard $m$ and all smaller indices, since a
solution below $m$ would force strict inequality in the opposite direction
at $m$. Each step shortens the interval and preserves any solution.
Test the final candidate for equality and $k\le a<U$. If either test
fails, no solution exists for these fixed $k,d,e$.
\end{proof}


\begin{thebibliography}{1}
\bibitem{ulas}
Maciej Ulas, \emph{On certain diophantine equations related to triangular
and tetrahedral numbers}, preprint, 15 November 2008,
\href{https://arxiv.org/abs/0811.2477v1}{arXiv:0811.2477v1} [math.NT].
\end{thebibliography}
\end{document}